\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=14pt,headsep=15pt,footskip=28pt]{geometry}
\usepackage{microtype,fancyhdr,xcolor}
\definecolor{navy}{HTML}{14344B}
\definecolor{teal}{HTML}{005F61}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdftitle={A local lifting theorem for mixing on ordered tuples},
 pdfauthor={Niqi Ao}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Om}{\Omega}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\A}{\mathcal A}
\newcommand{\V}{\mathcal V}
\newcommand{\C}{\mathcal C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{A local lifting theorem for mixing on ordered tuples}{title}
\begin{center}
{\LARGE\bfseries\color{navy} A local lifting theorem for mixing\\[3pt] on ordered tuples\par}
\medskip
{\large Niqi Ao}\par
\smallskip
{\small 27 December 2026}
\end{center}
\begin{abstract}
Fix $0<\tau\le 1/10$. Let $A\subseteq S_n$ be symmetric, contain the identity and have small tripling. Suppose that
$A$ contains the first $n$ powers of an element of order greater than $n$,
and that distinct members of $A$ agree on fewer than $n^{1-\tau}$ points.
Given a law $\sigma$ on $A$ sufficiently uniform on ordered $k$-tuples,
we bound the operator norm off constants of $u_A*\sigma$ on longer tuples,
where $u_A$ is uniform on $A$. A product of boundedly many independent samples from
this convolution increases the number of controlled coordinates by a
fixed proportion, even when $k$ is fixed as $n$ grows. The proof
adapts the short-list argument of Buci\'c, He and Ku\v{c}er\'ak, using
one cycle length, one random power and a two-stage conditioning estimate.
\end{abstract}

\section{The local statement}\label{sec:local}
Write $\Om_j(D)$ for the injections $[j]\to D$, with $\Om_j=\Om_j([n])$
and $|\Om_j|=(n)_j$. Products act from right to left. On real $\ell^2(\Om_j)$
with counting measure, let $U_g e_X=e_{gX}$, $M_j(\mu)=\E_{g\sim\mu}U_g$
and let $\Pi_j$ be projection onto the constants. Write $u_A$ for the uniform
law on $A$. Convolution denotes the law of the product in the indicated order. A law $\sigma$ on $S_n$ is \emph{precise at $k$} if
\begin{equation}\label{eq:prec}
 \max_{X,Y\in\Om_k}\big|(n)_k\Prob_{g\sim\sigma}(gX=Y)-1\big|\le n^{-100k}.
\end{equation}
This is the precision convention of \cite[\S17]{BHK}. Neither symmetry
of the law nor uniformity on its support is required.

\begin{theorem}\label{thm:main}
Fix $0<\tau\le 1/10$. There are $\eta,\rho>0$ and integers $k_0,C$
depending only on $\tau$ with the following property. Let $n$ be
sufficiently large and $k_0\le k\le n^{\tau/10}$. Suppose $\id\in A=A^{-1}
\subseteq S_n$ and
\begin{align}
 |A^3|&\le |A|^{1+\rho/12},\label{eq:trip}\\
 |\Fix(w)|&< n^{1-\tau}\quad (w\in A^2\setminus\{\id\}),\label{eq:fix}\\
 \{h,h^2,\ldots,h^n\}&\subseteq A\quad\text{for some }h\in S_n
                       \text{ with }\ord(h)>n.\label{eq:powers}
\end{align}
If $\sigma$ is supported on $A$ and precise at $k$, put $K=k+\lfloor\eta k\rfloor$.
For $\nu=u_A*\sigma$ one has
\begin{equation}\label{eq:norm}
  \|M_K(\nu)-\Pi_K\|_{2\to2}\le n^{-\tau\eta k/128}.
\end{equation}
In particular $A^C$ supports a law precise at $K$.
\end{theorem}

\section{Scope and reduction to lists}\label{sec:scope}
\para{Relation to earlier work}
Buci\'c, He and Ku\v{c}er\'ak \cite[Lemmas 21--26]{BHK} extend
precision by using a large family of words with few possible images on a
set of points. Their Lemma 26 assumes an earlier law at
$D=\lceil(\log n)^4\rceil$, a volume threshold at that scale and $k\ge D$.
Here we assume \eqref{eq:powers} and bound a specific convolution. Neither result directly subsumes the other.

Proposition 9 of \cite{BHK} also uses a high-order word, for the different
task of transporting tuples or obtaining small support.

We retain the resampling argument of \cite[\S17]{BHK} and the entropy
selection of \cite[Lemma 23]{BHK}. Lemmas~\ref{lem:comp} and~\ref{lem:harm} below are variants of
\cite[Lemmas 25 and 24]{BHK}, respectively. We split the conditioning
into two blocks so that the set of allowed images can have size $n^\tau$.
This permits a large centralizer to be used immediately. In the other
case a weighted choice of cycle length allows a single exponent in $[n]$.
We do not use the initial mixing step in \cite[\S4]{ET} or a diameter theorem.

\para{Parameters and growth}
One choice, with no attempt at optimization, is
\begin{equation}\label{eq:par}
 \kappa=\frac{\tau^2}{10^6},\qquad
 \zeta=\frac{\kappa^2}{10^4},\qquad
 \rho=\frac{\zeta}{100},\qquad
 \eta=\frac{\tau\zeta}{1024},\qquad k_0=\lceil4/\eta\rceil.
\end{equation}
Set $T=\log_n|A|$. Precision gives $|A|\ge(n)_k$, hence $T\ge k/2$.
Also $|A^{14}|\le n^{(1+\rho)T}$. Indeed
$|XZ||Y|\le |XY^{-1}||YZ|$ for finite nonempty sets in a group.
Fix a representation $g=x_g z_g$ and send $(g,y)$ to
$(x_g y^{-1},yz_g)$ injectively. Taking $X=A^{j-2}$, $Z=A^2$, $Y=A$
and iterating from $j=3$ proves the claim.

\begin{prop}[A criterion in terms of image lists]\label{prop:list}
Assume the hypotheses of Theorem~\ref{thm:main} except \eqref{eq:powers}.
Take integers
\[
 1\le m\le k/4,\qquad b=k-m,\qquad s=\lfloor\tau m/32\rfloor\ge1.
\]
Suppose $E\subseteq[n]$, $|E|\ge n^\tau$, and $\A\subseteq A^{12}$ satisfy
\begin{equation}\label{eq:lists}
 |\A|\ge n^{\rho T+m+s},\qquad |\A X|\le n^{\tau s/64}
                    \quad(X\in\Om_b(E)).
\end{equation}
Then $\|M_{k+s}(u_A*\sigma)-\Pi_{k+s}\|_{2\to2}\le n^{-\tau s/128}$.
\end{prop}

We first prove the criterion. We then construct $E,\A$ with $s\ge\eta k$.
All asymptotic estimates are uniform over the indicated integers for fixed
$\tau$. In particular, factors $\exp(O(m))$ equal $n^{o(m)}$ even for
bounded $m$.

\section{Conditioning on a sparse set}\label{sec:sparse}

Let $\epsilon=n^{-100k}$. Marginalizing \eqref{eq:prec} gives the same
relative error $\epsilon$ at lower levels. Inversion preserves this
bound by transposition. After prescribing $a$ images, at most $k-a$
further images have relative error at most $3\epsilon$ with respect to a
uniform completion, by division of probabilities.

\begin{lemma}[Two-stage comparison]\label{lem:comp}
Use the parameters of Proposition~\ref{prop:list} and fix $R\in\Om_b$.
Compare two experiments with the common constraint $gR\subseteq h'E$.
Here and below containment of a tuple refers to all its entries.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item Draw $g\sim\sigma$, then $h'\sim\sigma$ conditional on the constraint.
\item Draw $h'\sim\sigma$, then $g$ uniformly in $S_n$ subject to the constraint.
\end{enumerate}
For any tuple $B$ of $t\le m+4s$ distinct points outside $R$, the two
laws of $(h',gB)$ have total variation distance at most $n^{-\tau m/3}$.
\end{lemma}

\begin{proof}
Write $e=|E|$, $p_b=(e)_b/(n)_b$. For each $g$, the probability of the
constraint over $h'$ is $(1\pm\epsilon)p_b$. Thus the first experiment
can be replaced, at cost $O(\epsilon)$ in total mass of the absolute
difference, by independent draws with weight
$\ind_{\{gR\subseteq h'E\}}/p_b$. For the second experiment this
description is exact with uniform $g$.

Split $R=(R_0,R_1)$ with $|R_0|=k-2m$ and $|R_1|=m$. First prescribe
$gR_0=Z_0$ and $(h')^{-1}Z_0=Y_0\subseteq E$. Before applying the
remaining weight, $g,h'$ are independent given these prescriptions.
There are $N=n-k+2m$ remaining output labels. Put
$e'=e-k+2m$ and $p=(e')_m/(N)_m$. Normalizing the first constraint
by $(e)_{k-2m}/(n)_{k-2m}$ leaves precisely the weight
\[
                \ind_{\{gR_1\subseteq h'(E\setminus Y_0)\}}/p .
\]
Prescribe also $gB=Z$. The two masses of $(Z_0,Y_0,Z)$,
after the first normalization, agree up to relative error $O(\epsilon)$
since $k-2m+t\le k$. This replacement costs $O(\epsilon)$ in total,
as for every fixed $g$ the remaining weight has mean $1+O(\epsilon)$
over the conditioned $h'$.

Let $Q=gR_1$ under the first set of prescriptions including $Z$,
and let $Q_*$ be uniform on the $m$-tuples of the $N-t$ labels left.
Each projection of $Q$ to $r=m-4s$ entries has relative error at most
$3\epsilon$ since $k-2m+t+r\le k$. Writing $H=h'(E\setminus Y_0)$,
the remaining difference of densities on $h'$ is
\[
 D(h')=p^{-1}\big(\Prob_Q(Q\subseteq H)-\Prob_{Q_*}(Q_*\subseteq H)\big).
\]
The law of $h'$ here is conditioned only on $(h')^{-1}Z_0=Y_0$.

Expand $\E_{h'}D(h')^2$ using independent tuples $Q_1,Q_2$, each
drawn from either law. Put $J=|Q_1\cap Q_2|$. Since $h'$ has $2m$
coordinates of accuracy left, the expected normalized product of the two
indicators for fixed tuples is
\[
 (1+O(\epsilon))K(J),\qquad
 K(j)=\frac{(e')_{2m-j}}{(N)_{2m-j}\,p^2}\le p^{-1}.
\]
For $0\le l\le r$, conditioning on $Q_2$ and counting $l$ positions gives
\[
 \E\binom{J}{l}=(1+O(\epsilon))\binom ml\frac{(m)_l}{(N-t)_l}.
\]
In particular $\Prob(J\ge r)\le 2^{m+1}(2m/n)^r$. Each higher
binomial moment is at most $2^m\Prob(J\ge r)$. The inversion formula
\[
 \Prob(J=j)=\sum_{l=j}^m(-1)^{l-j}\binom lj\E\binom{J}{l}
\]
therefore bounds the sum of absolute differences of any two overlap
laws by $\exp(O(m))(\epsilon+(2m/n)^r)$. Subtracting a common
overlap law in the three terms of the square now gives
\begin{equation}\label{eq:tv}
 \E_{h'}D(h')^2\le
 \frac{\exp(O(m))}{p}\big(\epsilon+(2m/n)^r\big)
 \le n^{-7\tau m/10}.
\end{equation}
Indeed $p^{-1}\le(2n^{1-\tau})^m$, $r\ge(1-\tau/8)m$, and
$2m/n\le n^{-1+\tau/10}$. The exponent per $m$ is at most
$1-\tau-(1-\tau/8)(1-\tau/10)+o(1)\le-7\tau/10$.
By Cauchy--Schwarz the integral of $|D|$ is at most
$n^{-7\tau m/20}$. Averaging over the common first-stage masses,
of total mass $1+O(\epsilon)$, and projecting to $(h',gB)$ proves the claim.
\end{proof}

\section{A second moment for partial injections}\label{sec:harm}
A vector on $\Om_s([N])$ is \emph{harmonic} if its sum along each
coordinate is zero for every choice of the others. For a partial
injection $w$ on $[N]$, set $U_we_X=e_{wX}$ when all entries have
images and $U_we_X=0$ otherwise.

\begin{lemma}\label{lem:harm}
Suppose $n/2\le N\le n$, $1\le s\le n^{\tau/10}$, and $w$ has fewer
than $n^{1-\tau}$ fixed points. For a uniform $\pi\in S_N$ and any
real harmonic unit vector $v$ on $\Om_s([N])$,
\begin{equation}\label{eq:harm}
 \E_\pi|\av{v,U_{\pi^{-1}w\pi}v}|^2\le n^{-\tau s/16}.
\end{equation}
\end{lemma}

\begin{proof}
Partition pairs of input tuples $(X,Y)$ by the equalities between
their entries. In one class encode the pair by its $d$ distinct labels,
in order of first occurrence, as $Z\in\Om_d([N])$, where $s\le d\le2s$.
Put $F(Z)=v(X)v(Y)$. The sum of $\|F\|_2^2$ over all classes is $1$,
and there are at most $(s+1)^s$ classes.

Write $Z'=\pi^{-1}w\pi Z$ and give undefined outputs weight zero.
Injectivity preserves the class. Its contribution to the expanded
square is $\sum_Z F(Z)\E F(Z')$. Condition on an exact pattern
of matches between $Z'$ and $Z$, with $l$ matched labels. The pattern
probability is independent of $Z$. Given the pattern, the remaining
$d-l$ labels are uniform and distinct outside $Z$. The conditional
transition matrix is doubly stochastic by simultaneous relabelling.

\para{At least $s/4$ matches}
There are either at least $s/8$ loops or at least $s/8$ non-loop
arrows between the $d$ labels. Among the latter one may greedily
select $\lceil s/24\rceil$ disjoint arrows since both degrees are at
most one. Sampling the labels $\pi Z$ without replacement, first
specifying loop positions or disjoint ordered pairs of positions, gives
\[
 \Prob(l\ge s/4,\ Z'\text{ defined})
 \le 2^d(3n^{-\tau})^{\lceil s/8\rceil}
       +(3d^2/n)^{\lceil s/24\rceil}
 \le n^{-\tau s/10}.
\]
For a specified arrow, expose its tail before its head. The head has at
most one permitted label among at least $N-d$ remaining choices.
Each conditional matrix is a contraction, so the bound is multiplied
only by $\sum\|F\|_2^2=1$.

\para{Fewer than $s/4$ matches}
Fix the pattern and $Z$. We claim
\begin{equation}\label{eq:complete}
 \left|\sum_{Z'\ {\rm compatible}} F(Z')\right|
        \le (3s)^s n^{(d-s)/2}.
\end{equation}
First fix $X'$ in the output pair. In $Y'$ the coordinates shared
with $X'$ and the prescribed matches to $Z$ are fixed. Its free
coordinates must avoid the labels in $X'\cup Z$ as well as being
distinct from the entries already used. Apply inclusion--exclusion to
avoidance of the forbidden labels, keeping the distinctness within
$Y'$ throughout. Whenever one free coordinate is left unassigned, its
sum vanishes by harmonicity. Thus only assignments of all free
coordinates to distinct forbidden labels survive.

There are at most $(s+d)^s$ assignment types, specified by positions in
$X'$ and $Z$. For overlapping labels choose the $X'$ representative
first. The overlaps are prescribed by the pattern. Each type gives a
partially defined map $X'\mapsto Y'$ retaining all $2s-d$ shared
positions. A given $Y'$ has at most $n^{d-s}$ preimages. Applying
Cauchy--Schwarz to $\sum_{X'}v(X')v(Y')$ for each type proves
\eqref{eq:complete}.

Divide by $(N-d)_{d-l}$ and use $\|F\|_1\le n^{d/2}$. For this class
the absolute contribution conditional on the pattern is at most
\[
 3^d(3s)^s n^{l-s/2}.
\]
Average over patterns and sum over the $(s+1)^s$ possible classes.
Since $l<s/4$ and $\log_n s\le\tau/10\le 1/100$, this is at most
$n^{-s/5}$. Adding the two ranges proves \eqref{eq:harm}, including for
fixed $s$.
\end{proof}

\section{Proof of the image-list criterion}\label{sec:criterion}
Fix $k<j\le k+s$, set $i=j-s$, and write a fixed $i$-tuple as
$P=(P_0,R)$ with $|R|=b$ and $p=|P_0|=i-b\le m$. Thus $p\ge m-s+1$.
Let $v$ be a harmonic unit vector on the $s$-tuples outside $P$, extended
by zero to all of $\Om_s$. Take independent $d\sim u_A$ and $g\sim\sigma$,
and put $x=dg$. We estimate the squared norm of the conditional mean
of $U_xv$ given $xP$.

\para{Resampling}
Following \cite[Lemma 26]{BHK}, draw $h'$ as in the first experiment of
Lemma~\ref{lem:comp} independently of $d$ given $g$, and take an independent
uniform $a\in\A$. Record
\[
 z=dh'a^{-1},\qquad O=(g,h',z,dgP_0),\qquad Y=dgR,\qquad V=U_{dg}v.
\]
Given $O$, the pair $(d,a)$ is uniform on its fibre in $A\times\A$.
Resample an independent pair $(d',a')$ on that fibre and write $Y',V'$
for the corresponding values. We have
\[
 Y=za(h')^{-1}gR,\qquad (h')^{-1}gR\subseteq E.
\]
Consequently $Y$ has at most $n^{\tau s/64}$ possible values given $O$.
Put $p_y=\Prob(Y=y\mid O)$. Since $(O,Y)$ determines $xP$, orthogonal
projection followed by Cauchy--Schwarz gives
\begin{align}
 \E\|\E[V\mid xP]\|^2
 &\le \E\|\E[V\mid O,Y]\|^2
 =\E\left[\frac{\ind_{\{Y=Y'\}}}{p_Y}\av{V,V'}\right]\notag\\
 &\le n^{\tau s/128}\left(\E|\av{V,V'}|^2\right)^{1/2}.
 \label{eq:res}
\end{align}
Indeed the conditional second moment of the random multiplier is the
number of $y$ with $p_y>0$. The equality follows by summing over these
$y$ and using conditional independence.

\para{Changing only the last expectation}
In $\E|\av{V,V'}|^2$ replace the first experiment by the second,
keeping the subsequent sampling rules. To justify this change, expand
the square using four $s$-tuples in the support of $v$. After removing
the scalar coefficients, each term tests two simultaneous equalities
of images under $dg$ and $d'g$. Conditional on $d,a$, the resampling fibre depends on
$g$ only through $gP_0$. The term after averaging is thus a $[0,1]$-valued
function of $(h',gB)$, where $B$ consists of $P_0$ and the entries of the
four tuples, with repetitions removed. It is disjoint from $R$ and has
length at most $m+4s$. Lemma~\ref{lem:comp} bounds the total cost by
\begin{equation}\label{eq:cost}
 \|v\|_1^4n^{-\tau m/3}\le n^{2s-\tau m/3}\le n^{-8s}.
\end{equation}
This argument never replaces the distribution of the entire record $O$.

\para{The reference experiment}
For fixed $g,h'$, the number of fibres indexed by $(z,dgP_0)$ is at most
$|A^{14}|n^p$. Within each fibre either $d$ or $a$ determines the other.
Averaging the reciprocal fibre size over all pairs and using
\eqref{eq:lists} gives
\[
 \Prob(d=d'\mid g,h')\le
 \frac{|A^{14}|n^p}{|A||\A|}\le n^{-s}.
\]
In the second experiment, conditional on $h',gP,d,a,d'$, the restriction
of $g$ to the complement of $P$ is still a uniform bijection onto the
complement of $gP$. Indeed the constraint involves just $gR$, and the
resampling kernel sees only $gP_0$ in addition. If $d\ne d'$, restrict
$(d')^{-1}d$ to the complement of $gP$, deleting all arrows leaving it.
The resulting partial injection has fewer than $n^{1-\tau}$ fixed points
by \eqref{eq:fix}. The zero extension of $v$ makes its matrix coefficient
after uniform relabelling exactly $\av{V',V}$. Lemma~\ref{lem:harm} applies
with $N=n-i\ge n/2$. Thus \eqref{eq:res} and \eqref{eq:cost} give, uniformly in $P$,
\begin{equation}\label{eq:row}
 \E\|\E[U_xv\mid xP]\|^2
 \le n^{\tau s/128}
      \left(n^{-8s}+n^{-s}+n^{-\tau s/16}\right)^{1/2}
 \le n^{-\tau s/64}.
\end{equation}

\para{Passing to the full operator}
Write $\lambda_j=\|M_j(\nu)-\Pi_j\|_{2\to2}$.
For a harmonic unit vector $v$ on $\Om_j$ write $v_P$ for its row at
prefix $P$. Each row is harmonic on the complement of its prefix. For any
unit vector $u$, use \eqref{eq:row} by homogeneity, then Cauchy--Schwarz,
to get
\[
 |\av{u,M_j(\nu)v}|
 \le\sum_P \big(\E\|u_{xP}\|^2\big)^{1/2}
             n^{-\tau s/128}\|v_P\|
 \le n^{-\tau s/128}.
\]
Here $P\mapsto xP$ is bijective.

The orthogonal complement of the harmonic space is the sum of the
subspaces obtained by deleting one coordinate. The map from the direct
sum of $j$ copies of $\ell^2(\Om_{j-1})$ adding these pullbacks is an
equivariant surjection onto that complement. Its kernel and the orthogonal
complement of its kernel are invariant under each permutation. On the
latter space it intertwines the direct sum of the lower-level operators
with the restriction at level $j$. The intertwining holds for adjoints
too, since these average inverse permutations, and for the projections
by averaging over $S_n$. Applying it to the squared singular-value
operators gives the bound $\lambda_{j-1}$ on this complement.

Hence $\lambda_j\le\max(\lambda_{j-1},n^{-\tau s/128})$. For $j\le k$,
\eqref{eq:prec} bounds both absolute row and column sums of
$M_j(\sigma)-\Pi_j$ by $n^{-100k}$, and left multiplication by
$M_j(u_A)$ is contractive. Induction proves Proposition~\ref{prop:list}.
\hfill$\square$

\section{Choosing a cycle length}\label{sec:cycle}
We construct the lists in Proposition~\ref{prop:list} under all the
hypotheses of Theorem~\ref{thm:main}. Write $F_q$ for the union of
$q$-cycles of $h$ and $f_q=|F_q|$. Choose $\ell$ maximizing $qf_q$.
Set $F=F_\ell$, $f=f_\ell$, and $H_n=\sum_{q=1}^n1/q$. Then
\begin{equation}\label{eq:weight}
 \ell f\ge n/H_n,\qquad f\ge\sqrt{\ell f}\ge
 \max_{f_q>0} q,\qquad
 \sum_{q=1}^n f_q\,\frac{\gcd(q,\ell)}{\ell}\le f\, n^{o(1)}.
\end{equation}
Indeed $n=\sum_q f_q\le\ell f H_n$ and $f_q\ge q$ for every occupied
length. For the last inequality use $f_q\le\ell f/q$ and
\[
 \sum_{q\le n}\frac{\gcd(q,\ell)}q
 \le\sum_{d\mid\ell}\ \sum_{\substack{q\le n\\d\mid q}}\frac d q
 \le H_n\,d(\ell),
\]
where $d(\ell)$ counts divisors. Uniformly for $\ell\le n$ this is
$n^{o(1)}$. For every fixed $\gamma>0$, the bound $a+1\le p^{\gamma a}$
holds for all sufficiently large primes $p$ and all $a\ge0$. Each
remaining prime costs only a constant in this bound.

\para{One centralizer}
Let $w=h^\ell$ and $\C=A^6\cap C_{S_n}(w)$. Since $h^\ell\ne\id$,
\eqref{eq:fix} gives $\ell\le f<n^{1-\tau}$. We distinguish two cases.

Suppose $|\C|\ge n^{\zeta T}$. The permutation $w$ has a cycle of length
at least $n^\tau$. Indeed for every integer $1\le j<n^\tau$ we have
$\ell j<n$, so $w^j$ is nonidentity and belongs to $A$. Fewer than
$n^{1-\tau}$ points lie in $j$-cycles of $w$, as they are fixed by
$w^j$. The union over these $j$ cannot be all of $[n]$.

Let $E$ be the point set of a long cycle. Group $\C$ by the image of one
point of $E$ and translate a largest fibre on the left by the inverse
of one of its members. The resulting $\A\subseteq A^{12}$ has at least
$n^{\zeta T-1}$ members. Every member fixes the whole cycle since it
commutes with $w$ and fixes the chosen point. With
\[
       m=\lfloor\zeta k/8\rfloor,\qquad s=\lfloor\tau m/32\rfloor
\]
we have $\zeta T-1\ge\rho T+m+s$ since $T\ge k/2$. Also
$m\ge\zeta k/16$ and $s\ge\tau m/64\ge\eta k$ by \eqref{eq:par}.
This gives \eqref{eq:lists} with singleton image lists.

For the rest of the construction assume $|\C|<n^{\zeta T}$. We will
produce a larger family by permitting more than one image of each point.

\para{The order assumption}
The power range in \eqref{eq:powers} suffices because we only test
$\ell j<n$ above. Under \eqref{eq:fix} and \eqref{eq:powers} the order of $h$ in fact exceeds every
fixed power of $n$ for large enough $n$. Otherwise the number of cycle
lengths would be $n^{o(1)}$ by the same divisor bound, yet each occupied
class has size less than $n^{1-\tau}$ since $h^q\ne\id$ for $1\le q\le n$.

\newpage
\section{The small centralizer case}\label{sec:small}
\para{Preimage counts}
For a tuple $X$ of distinct points let $\mathcal P_F(X)$ be the set of
tuples $Z$ in $F$ for which $vZ=X$ for some $v\in A$. We use the
counting argument of \cite[\S15]{BHK} to show
\begin{equation}\label{eq:pre}
                |\mathcal P_F(X)|\le n^{(\zeta+\rho)T}.
\end{equation}
Choose a representative $v_Z$ for each $Z$. With $Q=|AX|$ there are
at least $|A|/Q$ members $u$ of $A^2$ fixing $X$ pointwise, by taking
quotients in a largest fibre. The products $p=uv_Z$ are distinct
since $p^{-1}X=Z$. Their conjugates $pwp^{-1}$ lie in $A^7$ and fix
$X$ pointwise, since $w$ fixes $F$. Each occurs at most $|\C|$ times,
by taking quotients of the conjugators. Left translate the conjugates
by representatives of the $Q$ images of $X$. These translates are
disjoint, giving
\[
 n^{(1+\rho)T}\ge |A^8|
 \ge Q\,\frac{|A|}{Q}\,\frac{|\mathcal P_F(X)|}{|\C|}.
\]
This proves \eqref{eq:pre}.

\para{Simultaneous inverse lists}
We include the entropy selection from \cite[Lemma 23]{BHK} for
completeness. There exists $\V\subseteq A$ with
\begin{equation}\label{eq:inv}
 |\V|\ge n^{0.96T},\qquad
 I_z=\{y\in F:\ vy=z\ \text{for some }v\in\V\},\qquad
 |I_z|\le n^\kappa\quad(z\in[n]).
\end{equation}
Start with $A$. For a given output, call an input in $F$ frequent if
at least a fraction $n^{-3}$ of the current family maps it to that
output. While an output has more than $n^\kappa$ frequent inputs,
take the least such output $X_i$, choose $Y_i$ uniformly from its first
$\lceil n^\kappa\rceil$ frequent inputs, and restrict to $vY_i=X_i$.
Outputs are distinct, as are inputs.

Suppose every branch takes at least $r=\lfloor T/100\rfloor$ steps.
Use entropy in base $n$. Independently retain each index through $r$
with probability $p=\kappa/2$, forming $J$. For fixed $J$, \eqref{eq:pre}
gives $H(Y_J\mid X_J)\le(\zeta+\rho)T$, since each surviving permutation
maps $Y_J$ to $X_J$. On the other hand,
\[
 \E_J H(Y_J\mid X_J)
 \ge p\sum_{i=1}^r H(Y_i\mid Y_{<i})-p\,\E_J H(X_J)
 \ge p(\kappa-p)r .
\]
Indeed the chain rule gives a lower bound by summing
$H(Y_i\mid Y_{<i},X_J)$ over $i\in J$. The information loss
$I(Y_i;X_J\mid Y_{<i})$ is unchanged by toggling $i$ in $J$ because
$X_i$ is determined by $Y_{<i}$. Summing the losses over all $i$ gives
at most $H(X_J)\le |J|$. This proves the display. Since $r\ge T/200$, the bounds contradict $\zeta+\rho<\kappa^2/800$.

Choose a branch stopping earlier. Delete all members using any infrequent
input-output pair in $F\times[n]$. The loss is at most a fraction $1/n$,
so at least $(1-1/n)n^{T-3r}\ge n^{0.96T}$ members remain. They satisfy
\eqref{eq:inv}.

\para{What remains}
The restriction bounds the number of possible inputs for every output.
The criterion asks for a bound in the other direction. Simply reversing
the maps would also move the domain $F$. Instead we keep $F$ fixed
and compare two representations of the same product.
\newpage
\para{One random power}
Here we modify the conversion from preimages to images in
\cite[\S15.4]{BHK}. Fix $u,v\in\V$, choose $j$ uniformly from $[n]$,
and form $z=uh^jv^{-1}$. If $u'h^j(v')^{-1}=z$ with $u',v'\in\V$ and
$u'y=ux$ for $y\in F$, then
\begin{equation}\label{eq:tests}
             y\in I_{ux},\qquad h^{-j}y\in I_{vh^{-j}x}.
\end{equation}
Indeed $z^{-1}u'y=v'h^{-j}y$ and $h^{-j}$ preserves $F$.

For $x\in F_q$ condition on $j\bmod q$. The second list is now fixed.
As $j$ runs through the $a$ available exponents in that residue class,
$h^{-j}y$ cycles with period $\ell/\gcd(q,\ell)$, with distinct points
in a period. Since $a\ge\lfloor n/q\rfloor\ge n/(2q)$, a given $y$
in the first list passes the second test with probability at most
\[
             n^\kappa\left(\frac{\gcd(q,\ell)}{\ell}+\frac{2q}{n}\right).
\]
Thus the expected number of pairs $(x,y)$ satisfying \eqref{eq:tests}
is at most
\[
 n^{2\kappa}\sum_q f_q
 \left(\frac{\gcd(q,\ell)}{\ell}+\frac{2q}{n}\right)\le f n^{3\kappa}.
\]
Here \eqref{eq:weight} controls the first sum and gives
$n^{-1}\sum_q q f_q\le f$ for the second. The latter bound accounts
for the incomplete final period.

Fix a $j$ for which at least half the pairs $(u,v)$ have at most
$2f n^{3\kappa}$ candidates. Take a largest fibre of $z$ among those
pairs, fix one pair $(u,v)$ in it and let $\A$ consist of the first
components of this fibre. As $z\in A^3$ and $u'$ determines $v'$,
\[
 |\A|\ge|\V|^2/(2|A^3|)\ge n^{0.9T}.
\]
For each $y\in F$, every image $u'y$ equals $ux$ for an $x$ passing
both tests with $y$. Hence $\sum_{y\in F}|\A y|\le2f n^{3\kappa}$.
Taking $E=\{y\in F:|\A y|\le n^{5\kappa}\}$ gives
$|E|\ge(1-2n^{-2\kappa})f\ge n^\tau$ by \eqref{eq:weight}.

Now take $m=\lfloor k/4\rfloor$. Then $s=\lfloor\tau m/32\rfloor
\ge\tau k/512\ge\eta k$ and $0.9T\ge\rho T+m+s$. For every $X\in\Om_b(E)$,
\[
 |\A X|\le n^{5\kappa b}\le n^{\tau s/64},
 \qquad 5\kappa k\le\tau^2 k/32768 .
\]
This verifies \eqref{eq:lists} also in the small centralizer case.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In either case apply Proposition~\ref{prop:list} and restrict to functions
of the first $K$ coordinates. This gives \eqref{eq:norm} by equivariance.
Take $r=\lceil 30000/(\tau\eta)\rceil$ independent samples from $\nu$
and multiply them. Since $\Pi_K$ commutes with and absorbs $M_K(\nu)$,
the error in operator norm is at most $n^{-r\tau\eta k/128}\le n^{-101K}$.
Every entry error satisfies the same bound, giving \eqref{eq:prec}
at $K$ with $C=2r$.
\end{proof}

\para{Radius accounting}
For $A=B_W$ it is enough to have $h\in B_U$ and $W\ge nU$ to supply
\eqref{eq:powers} when $\ord(h)>n$. Both uses of powers respect this
bound. Testing short cycles uses exponents $\ell j<n$, and the list
construction samples $j\le n$. No uniform choice modulo $\ord(h)$
is needed.
\newpage
\section{Iteration in a word ball}\label{sec:iterate}
Let $B_R$ denote the closed ball of integer radius $R$ for a symmetric
generating set of $G\le S_n$. The next consequence starts with an
ordinary random walk at a fixed degree. The exponent implicit in its
radius is large.

\begin{cor}\label{cor:balls}
Fix $\tau$ and $k_0$ as in Theorem~\ref{thm:main}. Suppose $n$ is
sufficiently large, $G$ is $k_0$-transitive and $B_U$ contains an element
of order greater than $n$. For some $W\le U n^{O_\tau(1)}$, either
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item some nonidentity element in $B_W$ fixes at least $n^{1-\tau}$ points, or
\item $B_W$ supports a law precise at $\lfloor n^{\tau/10}\rfloor$.
\end{enumerate}
\end{cor}

\begin{proof}
Choose a symmetric generating subset of size $q\le 2\log_2(n!)$ by
adjoining a generator and its inverse whenever the generated subgroup
increases. On the $N=(n)_{k_0}$ tuples take the lazy walk which stays
put with probability $1/2$ and otherwise uses a uniform letter of this
subset. It is connected and reversible with uniform stationary law.
For a real function of range $D$, summing squared differences on a
simple path between its extremes gives Dirichlet energy at least
$D^2/(2qN^2)$. The variance is at most $D^2$. Thus the spectral gap is
at least $1/(2qN^2)$ and the spectrum is nonnegative. Taking
$\lceil 2qN^2\log(Nn^{100k_0})\rceil$ steps gives \eqref{eq:prec} at
$k_0$ by the operator norm bound.

Start with $W$ equal to the maximum of this walk length and $nU$, and retain the current precise law. At each
step put $A=B_W$ and $T=\log_n |A|$. Condition \eqref{eq:powers}
persists. If \eqref{eq:fix} fails, stop at radius $2W$. If \eqref{eq:trip}
fails, triple $W$ while retaining $k$, so $T$ grows by a factor exceeding
$1+\rho/12$. Otherwise apply Theorem~\ref{thm:main}, replace $W$ by
$CW$, and increase $k$ by $\lfloor\eta k\rfloor\ge\eta k/2$.

Stop upon reaching the desired level, taking a marginal if needed.
Both parameters are nondecreasing and bounded by $n$. Each update adds
a positive constant depending only on $\tau$ to $\log k+\log T$.
There are $O_\tau(\log n)$ updates of bounded radius ratio.
\end{proof}

\noindent The first alternative gives a fixed-point count, which can still be a
vanishing fraction of the degree. Passing from this count to a positive proportion of fixed points or to
a diameter estimate needs further input.

\para{Size of the constants}
For $\tau=10^{-3}$, the alternatives are $n^{0.999}$ fixed points and precision
on $\lfloor n^{0.0001}\rfloor$ coordinates. The initial degree supplied
by \eqref{eq:par} is $4.096\cdot10^{34}$. It is independent of $n$, so a
walk at that degree has polynomial cost, but the exponent is impractical.
For $S_n$ or $A_n$, the required fixed degree of transitivity holds
for all sufficiently large $n$.

\medskip
{\small\noindent\textbf{AI assistance.} ChatGPT was used extensively in developing
the arguments, checking estimates and drafting this note.\par}
\end{document}